\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=28mm,right=28mm,top=25.5mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage{fancyhdr}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={The exact maximum finite delay of one-axis substitution coverage in K3 and LP},pdfauthor={Luca Pezzullo}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\ph}{\varphi}

\newcommand{\Kthree}{\mathrm{K3}}
\newcommand{\LP}{\mathrm{LP}}
\begin{document}
\begin{center}
{\LARGE\bfseries The exact maximum finite delay of one-axis substitution coverage in K3 and LP\par}
\vspace{10pt}
{\large Luca Pezzullo\par}
\vspace{4pt}
University of Padova, Italy\\
\href{mailto:luca.pezzullo@unipd.it}{luca.pezzullo@unipd.it}\\
December 31, 2026
\end{center}
\thispagestyle{plain}
\noindent\textit{Preface on the use of AI.} This work was developed with extensive use of OpenAI ChatGPT. The models contributed to the mathematical constructions, the development and internal checking of the proofs, the design, implementation and execution of finite checks, and the drafting, translation and revision of the manuscript.

\begin{abstract}
Let two visible slots of a three-valued context share a growing vocabulary, with all other vocabulary multiplicities fixed. We consider ordinary recalculation of substitution endpoints in strong Kleene logic and the logic of paradox, in the class of monotone Boolean response families with at most one varying visible singleton signal. For a finite delay and a negative-clause core of size $r\ge 50$, we determine the exact maximum:
\[
\ell_r=\min\left\{t\ge0:(2^{b_t}-1)\binom{t}{b_t}\ge F_{r+1}-1\right\},
\qquad b_t=\left\lfloor\frac{2(t+1)}3\right\rfloor.
\]
The proof combines a tight typed-clause conflict bound with a parameter encoding in four ranks and a crown with one rigid maximal row. The rank size in the formula is the width of the information poset after deletion of the principal ideal of a total word. Relative to the full-width threshold $h_r$, the delay can differ by at most one. Two indices at which it differs must satisfy $s>20r/19$; rigorous interval computations exclude all such indices between $50$ and $10^6$. The existence of any later exception remains open.
\end{abstract}


\section{Introduction and main results}
The failure of substitution coverage is a collective obstruction: each point may admit a requested outcome while no single choice of local substitutions realizes all of them. Earlier work \cite{interderivability,fibonacci,spectra,stability,oneaxis} studies conflicts, their extremal sizes and stability under language extension. In particular, the common-vocabulary problem in \cite{stability} extends the vocabulary of every slot; it is not the two-visible-slot section studied here. The one-axis relative clause obstruction problem in \cite{oneaxis} concerns the size of inclusion-minimal unbounded families. The present question concerns the exact largest \emph{finite} delay for the corresponding visible-pair extension, including the loss of freedom on total local valuations.

Write $F_0=0$, $F_1=1$, $F_{n+2}=F_{n+1}+F_n$. For $t\ge0$ put
\[
 b_t=\left\lfloor \frac{2(t+1)}3\right\rfloor,\quad
 B_t=\binom t{b_t},\quad w_t=2^{b_t}B_t,\quad p_t=(2^{b_t}-1)B_t.
\]
For $r\ge50$ let $M=F_{r+1}$ and define $h_r=\min\{t:w_t\ge M\}$ and
$\ell_r=\min\{t:p_t\ge M-1\}$. The definitions of coverage, the core and the indices $\rho(r),\rho_{A,O}(r)$ are given in Section~\ref{sec:model}.

\begin{theorem}[Exact finite delay]\label{thm:A}
For ordinary recalculation and globally one-axis families, in each of $\Kthree$ and $\LP$, for exact-value and designation observations, if $r\ge50$, then
\[
 \rho(r)=\rho_{A,O}(r)=\ell_r.
\]
The maximum is attained in a section in which every multiplicity other than that of the visible pair is zero.
\end{theorem}

\begin{theorem}[Separation of arithmetic exceptions]\label{thm:B}
For $r\ge50$, $\ell_r\in\{h_r,h_r+1\}$, and, for $t=h_r$,
\[
 \ell_r=h_r+1\quad\Longleftrightarrow\quad
 0\le w_t-F_{r+1}\le B_t-2.\tag{E$_r$}\label{eq:exception}
\]
If $50\le r<s$ both satisfy \eqref{eq:exception}, then $s>20r/19$. Thus the number of exceptions up to $R$ is $O(\log R)$. They are absent for $50\le r\le10^6$.
\end{theorem}

The full cubical width $w_t$ is classical (see Metropolis and Rota \cite{metropolis}); deletion problems for Boolean lattices were studied by Logan \cite{logan}. The removed-vertex rank counts also occur in the probabilistic problem treated in \cite{faceavoid}. Here the necessary parameter resource is instead the residual width $p_t$, because an additional negative requirement can be forced at a total word. The difference between the two thresholds is real at the level of individual families: Section~\ref{sec:lower} gives an exact construction, not merely a sufficient obstruction. The asymptotic main term $r\log_3\ph+\tfrac12\log_3r+O(1)$ follows from the width estimates but does not identify which integer threshold applies. The arithmetic assertion in Theorem~\ref{thm:B} is independently meaningful, without the logical identification in Theorem~\ref{thm:A}. It concerns proximity of Fibonacci numbers to weighted ordinary binomial coefficients, rather than spacings between generalized binomial coefficients as in \cite{cnomial}.

\section{Semantics and the one-axis model}\label{sec:model}
\paragraph{Information order.} Here $\preceq$ and $\le$ both denote the information order when applied to valuations. Write $u=1/2$ and let $D_t=\{u,0,1\}^t$ with the product of the order $u<0$, $u<1$, with $0,1$ incomparable. Write $T_t=\{0,1\}^t$ for the total words. The empty word is total. Terms use minimum, maximum, $1-a$ and Boolean constants. Their evaluations are monotone in the information order; in $\Kthree$ only $1$ is designated, in $\LP$ both $1$ and $u$ are designated.

A context is a term with slots $x,y,1,\ldots,d$, each with a local vocabulary and a reference term. Every occurrence of a slot receives the same local term with the same designated evaluations as its reference. Old variables may also be external to every slot. New variables have a nonempty type (the slots that read them); the allowed types cover the slots and include $S=\{x,y\}$. At any fixed multiplicity vector the local endpoints are recalculated on the resulting vocabulary. Coverage means that every term-definable observation lying pointwise between the resulting extreme observations of the context is realized by coordinated local substitutions. For designation observations the same construction applies with the two possible observations at active rows.

\paragraph{Local choice representation.} For a finite vocabulary $Y$, let $m_v$ be the conjunction of all literals determined and true at $v$ (empty conjunction $1$). For an upset $U\subseteq D_{|Y|}$ let $L(U)=\bigvee_{v\in U}m_v$ and put $J_Y=\bigvee_{a\in Y}(a\wedge\neg a)$. Then $L(U)$ is $1$ on $U$, $0$ where no refinement belongs to $U$, and $u$ elsewhere. For disjoint upsets $U,Z$ covering the total evaluations,
\[
 (L(U)\vee J_Y)\wedge\neg L(Z)
\]
has exactly the one-set $U$ and zero-set $Z$. Indeed, if a partial word is outside both upsets, the first factor is $u$ and the second is $u$ or $1$. Thus for a K3 reference with one-set $U$, all candidates range between $t_{\rm ref}\vee J_Y$ and $L(U)$ in the information order. The latter is determined on the active choice points outside $U$ (choice $0$ replaces $u$), and any relative upset of these points can be prescribed by specifying $Z$, including the mandatory total zeros. The LP construction follows by complementing the one- and zero-sets. Thus on active points the high bit means choosing the determined value in place of $u$; this is a Boolean choice that is increasing on its projected information order. The same representation applies to the target term on the full vocabulary: on active points arbitrary relative upsets are realizable, while inactive observations are fixed. Comparable active outputs have the same determined value, so this assertion is valid for both exact and designation observations.

\paragraph{Responses and indices.} To define the original response family, temporarily simulate a partial digit for each allowed new-variable type, even if its multiplicity is zero. At an active valuation the choice bits give a nonconstant monotone Boolean function $f_v(x,y,s_1,\ldots,s_d)$ in a prescribed finite family $\Lambda$. The actual functions after rigidities may leave the family. For comparable active old rows $v\le w$ we have $f_v\le f_w$ pointwise. One may see this directly by evaluating the lower or upper local endpoint at each slot; information monotonicity of the resulting terms implies monotonicity of the high output bit. Fix all multiplicities except that of $S$. A row is then a valuation of every old and frozen variable; the remaining parameter is in $D_t$ and is read by $x,y$ only.

For a response $f$ define $D_f=\{s\in\{0,1\}^d:f(11,s)=1,\ f(00,s)=0\}$ and $T_i(s)=f(e_i,s)$ for the two visible singleton inputs. On $D_f$ the four letters are $A=x\wedge y$, $x$, $y$, $O=x\vee y$. We assume there is one global choice of the names $x,y$ for which $T_y$ is constant on every nonempty $D_f$. Thus the variable profiles are $A,x$ and $y,O$. The presence of a letter means its occurrence on some $D_f$ in the family, not necessarily as a pure response. The domain $D_f$ is order-convex in the Boolean cube.

Let $R_S(\Lambda)$ be the supremum (including zero) of the $S$-coordinate of product-order minimal vectors at which coverage fails, over all admissible contexts with original responses in $\Lambda$ (a context may use a subfamily). A bound on the level to which every failing section can be compressed bounds this index. We maximize the finite values of $R_S(\Lambda)$ over families with the given core size $r$; $\rho_{A,O}(r)$ restricts to families with both letters.

\paragraph{Clauses and core.}
Use signed literals $+i$ and $-i$ for $s_i$ and $1-s_i$; $\bar a$ denotes the opposite of a literal $a$. A pure positive or negative clause on a nonempty set $J$ is its disjunction $+J$ or $-J$. The ordinary clauses of $f$ are the inclusion-minimal pure clauses valid on $D_f$. For a varying signal add minimal positive clauses valid on the one-fiber and minimal negative clauses valid on the zero-fiber, omitting ordinary clauses; these are the extras. On a nonempty convex domain ordinary clauses describe it exactly, and, together with the respective extras, describe the two fibers. To see this, the pure positive clauses define the upward closure of the relevant set and pure negative clauses its downward closure. Convexity yields the domain; monotonicity yields the fiber under activity. Each literal in a minimal clause has a single-true-literal witness, and an extra has an active all-false witness. An empty active domain needs no clauses; it is detected as base infeasibility.

The core $N$ is the union of the indices in the ordinary and extra negative clauses of the family; put $r=|N|$. Retain only clauses supported inside $N$. Setting all other bits to one at every row preserves all ordinary and extra constraints: clauses that disappear are positive and automatically satisfied, and no negative clause is changed. Conversely a pure clause on $N$ valid after normalization is valid originally by application of normalization to each witness. Projection orders and rigidity are preserved. In particular the normalization preserves signals and provides normalized witnesses. The families and cores here are those of this ordinary recalculation convention, not a core computed after deleting individual contacts.

\section{Base feasibility and transmission}\label{sec:transmission}
Write $vR_iw$ if the projected row at slot $i$ is below the projected row at $w$, without the residual parameter. Set $vE_iw$ if $vR_iw$ but $v\not\le w$. Hidden bits $s_v$ are common to all parameters, are increasing for their $R_i$ and equal one on total projections. Let $p_v$ denote the response after hidden rigidities at a partial parameter. Drop the constant rows, whose values are fixed; the remaining active rows form a convex set because their low and high endpoint values differ and their order is informational. At a total parameter fix to one the visible slots whose base projections are total, obtaining $q'_v$. If $q'_v\equiv1$, put $q_v=p_v$ and use a partial parameter for a negative request; otherwise put $q_v=q'_v$ and use a total parameter for such a request. This test precedes the choice of free hidden bits. Under base feasibility the effective negative cannot be constant zero on every hidden state unless activity already fails.

\begin{proposition}[A simultaneous sufficient system]\label{prop:system}
Consider a positive and a negative copy of each active row. With visible bits $X_v,Y_w\in\{0,1\}^2$ impose
\[
 p_v(X_v,s_v)=1,\qquad q_w(Y_w,s_w)=0,\qquad
 X_{v,i}\le Y_{w,i}\quad(vE_iw,~i=x,y).
\tag{3.1}\label{eq:system}
\]
Existence of a solution with the hidden orders and rigidities implies coverage at every parameter level of the section.
\end{proposition}
\begin{proof}
For an arbitrary increasing request, set each visible bit to one on the upward closure in its local projection (including the parameter) of the positive requests where its $X$ bit is one, and on total projections. If a positive request transmits a one to a negative, its row cannot globally precede the negative row, since the parameter words are ordered and the requested upset excludes the negative. Hence the transmission is allowed in \eqref{eq:system}. Rigid ones propagate only to rigid projections. At partial negatives $p\le q$; at total negatives not removed by the fallback, the rigidities have already been incorporated in $q$. The conditions therefore give the requested values on all active points. Extend the local choices by the representation in Section~\ref{sec:model}.
\end{proof}

Define the full base $\Omega$ as the hidden orders and rigidities together with
\[
 p_v(11,s_v)=1,\qquad q_v(00,s_v)=0\quad\text{for all active rows}.
\]
The reduced base $\Omega_0$ replaces the second equation by $p_v(00,s_v)=0$. Under $\Omega_0$ all states are active. Under $\Omega$, a nonfallback negative with effective $y$-rigidity has $T_y=0$ and letter $x$; effective $x$-rigidity imposes $T_x=0$ and has letter $y$. Both visibilities rigid give the fallback case. A variable total constraint under effective $x$-rigidity is therefore a negative signal constraint on the full active domain, in addition to $\Omega_0$. Under the common one-axis assumption $p_y(v)=T_y(s_v)$ is independent of the model, even in $\Omega_0$; $q_y$ is independent in $\Omega$.

Use in each copy variables $X=x$ and $Z=1-y$. The four active letters give the following exact implication system, with $p_i,q_i$ denoting singleton evaluations:
\[
\begin{array}{c|c|c|c}
\text{copy}&\text{source}&\text{internal implication}&\text{contact}\\ \hline
+v& X\ (p_y=0)&Z\Rightarrow X&Z\Rightarrow p_x=1\\
-w& Z\ (q_y=1)&X\Rightarrow Z&X\Rightarrow q_x=0
\end{array}
\]
An $E_x$ arc transmits $X$ from a positive to a negative; an $E_y$ arc transmits $Z$ from a negative to a positive in the reverse direction. Both statements follow from \eqref{eq:system}; the table follows by direct evaluation of $A,x,y,O$. The least closure from these sources is fixed by the rows and determines every reached contact. If the hidden base plus all reached contacts is feasible, assigning the reached variables one and all others zero solves \eqref{eq:system}. Consequently every failing section has an infeasible base or an inconsistent collection of reached contacts. Minimal paths from sources to contacts may be chosen so that no subsequent visit is a source before the terminal visit. Every visit after the first arc is a contact. Conversely, to certify failure it suffices to realize the base constraints and an inconsistent selection of contacts by parameter-labelled visits: along each arc the parameter on the positive visit must be $\le$ that on the negative visit; any globally ordered positive-negative pair must have parameter words not ordered in that direction. Then upward closure of the positive requests gives an admissible target avoiding the negatives.

\section{Signed conflicts and their finite weights}\label{sec:weights}
For the retained clauses, use a signed graph on $2r$ literals: distinct terms $a,b$ of a clause give arcs $a\to\bar b$ and $b\to\bar a$. Paths of length zero are permitted. A mark is a nonempty selection of literals in an extra, with one of the following justifications.
\begin{itemize}
\item A positive mark is external if $A$ occurs in the family; a negative mark is external if $O$ occurs.
\item A negative mark in profile $A,x$ is direct if there are an active all-false witness for the extra and active single-true witnesses for every selected term, all with a common active predecessor. For a positive mark in profile $y,O$ require a common active successor instead.
\end{itemize}
Here the witnesses are for the whole extra, not just for its selection. Direct marks are closed under nonempty subselection. The same is true of external marks. The two obstruction conditions of the relative typed-clause problem \cite[Theorem 2.1]{oneaxis} are
\begin{description}
\item[(E)] a two-term mark $\{a,b\}$ with $\bar b\leadsto a$;
\item[(F)] distinct terms $a,b,c$ of a retained clause with $\bar b\leadsto a$ and $s\leadsto c$ for some seed $s$, where seeds are the opposites of singleton marks.
\end{description}
The clause-system result by itself is not a semantic transfer result. We give the implication needed here, and below prove the bounded direction by explicit compression.

In an auxiliary typed clause system, variables of each hidden type can be used in any number; each clause has distinct types. Fixed clauses are subclauses of retained clauses and artificial units of either sign. A marked clause can be deleted at cost one. When paying only one sign, mark occurrences of that sign alone have cost one and all others have cost zero. For each literal $a$ define the least nonnegative weights by iterating from zero the inequalities
\[
 W_{\bar a}\ge \delta_C+\sum_{b\in C\setminus\{a\}}W_b
 \quad(a\in C),
 \tag{4.1}\label{eq:weights}
\]
where $C$ ranges over the allowed fixed or marked subclauses, with its cost $\delta_C$. Set $Q=\max_a(W_a+W_{\bar a})$ (zero for an empty core).

\begin{lemma}[Trees and reachability]\label{lem:trees}
For both-sign costs the weights are finite if and only if (E) and (F) are absent. When they are finite, they stabilize after at most $2r$ iterations; in the finite case the one-sign costs are also finite.
\end{lemma}
\begin{proof}
A literal has positive weight precisely when it is reachable from a paid seed. Each iteration constructs a finite rooted clause tree: a rule with head $\bar a$ produces a clause with port $a$, and each other term $b$ is joined to a tree with head $b$. We allow unit leaves of cost zero. Thus the rule forces the literal at its port true if all other clauses are satisfied, or, equivalently, forces the opposite port at the adjoining occurrence false; the weight is the number of paid nodes. Joining the two opposite roots gives a closed tree with one variable per edge and opposite signs at the two ends of each edge.

On a directed cycle a rule adds a positive contribution precisely if it is paid or if some other premise has positive weight. A paid contribution on a cycle implies a paid two-term mark by subselection, giving (E). A side premise of positive weight on a cycle gives (F). Conversely (E) supplies a positive increment on a cycle; (F) supplies a side premise with a finite positive tree which can be added at every traversal. In either case repetition gives unbounded finite trees. Without either condition, every rule inside a strongly connected component transfers its one cyclic input at zero extra cost, with all side premises of weight zero. A repeated literal along a root--leaf branch can then be removed without reducing the cost. A maximizing tree has depth at most $2r$; iteration stabilizes. The one-sign recurrence is bounded by the both-sign recurrence.
\end{proof}

\begin{proposition}[Semantic transfer]\label{prop:transfer}
A family has $R_S(\Lambda)=\infty$ if and only if (E) or (F) holds. This holds for all four observation conventions considered here. The bounded direction follows from the compression argument in Section~\ref{sec:upper}, which requires only the absence of (E),(F); here we prove the unbounded direction.
\end{proposition}
\begin{proof}[Proof of the unbounded direction]
We detail the transfer, since finiteness of an abstract clause system does not automatically imply a result about local term substitutions.

A closed tree from Lemma~\ref{lem:trees} with $v$ vertices has exactly $v-1$ true literal occurrences in every assignment. It is impossible to satisfy every node. If any one node is omitted, orient the edges away from it and make the child's end of each edge true. Every other node then has exactly one true term. With unbounded cost, take a tree with arbitrarily many marked nodes. Retain the smallest subtree spanning its marked nodes, deleting the terms on removed edges. The remaining nodes are nonempty subclauses, leaves are marked, and any artificial units have disappeared. Marks stay valid by subselection. Among arbitrarily many marked nodes we may choose arbitrarily many with the same signed support, supplying response and justification: the family is finite. These chosen nodes have the same sign and are nonadjacent. All other nodes can be treated as fixed.

For a finite poset $D$ write $\mu(D)$ for the number of its upsets. Fix $j\ge1$, set $n=1+\mu(D_{j-1})$, and choose $\binom n2$ such marked nodes, one per position $(a,b)$ with $1\le a<b\le n$. The following encoding uses old variables, so the number of positions is not constrained by $t$. Use markers, specified as $1$ or $u$ on the block:
\[
 B_{ab}=\{A_{ab}\}\cup\{A_{cd}:b\le c<d\le n\},\quad
 v_{ab}=B_{ab}\cup\{T_a,J_a\},\quad
 w_{ab}=B_{ab}\cup\{T_a,T_b,J_b\}.
\]
Sets denote markers at one, all others at $u$. Take the interval hull of the endpoints. Across endpoints the only strict orders are $v_{bc}<w_{ab}$ for $a<b<c$. The transmitting visible omits the $J$ markers; all other markers are read. The only extra comparisons between endpoints are the matched comparisons $v_{ab}\to w_{ab}$. More generally the only extra comparisons in the entire interval hull are the matched endpoint comparisons. Indeed, each row has a unique $J$ index. If two rows with different indices $a,b$ are projected in order, the complete $T_a$ of the first forces the second to lie below $w_{ab}$, with $a<b$. The first lies above some $v_{ae}$, and containment of $A_{ae}$ in $B_{ab}$ forces $e=b$. No additional $T_c$ with $c<a$ in the first can occur in the second, and it has no additional $A$ marker outside $B_{ab}$; thus the first is $v_{ab}$. The second has all $B_{ab},T_a$ from the first and all $T_b,J_b$ from its own index, hence is $w_{ab}$. If the $J$ indices agree the projection order is already global. Complete private copies of the marker systems preserve this argument.

For a target upset write $P_{ab},Q_{ab}$ for its high sets at $v_{ab},w_{ab}$. Cross-comparisons force $P_{bc}\subseteq Q_{ab}$ for $a<b<c$. A position has a difference if $P_{ab}\setminus Q_{ab}$ is nonempty. Every position can have a difference exactly when $n\le\mu(D_t)$: put $L_a=\bigcup_{c>a}P_{ac}$. Then $P_{ab}\subseteq L_a$ and $L_b\subseteq Q_{ab}$; a difference implies $L_a\ne L_b$. Conversely choose $n$ distinct upsets in nonincreasing order of cardinality and set $P_{ab}=L_a,Q_{ab}=L_b$. Close the positive endpoint requests upwards. This preserves the negative endpoint requests and gives all differences.

Here are the four implementations of a marked node. In each, a difference forces its selected disjunction, after the omitted terms have been set false and the test tuple made active. An external letter $A$ or $O$ need not be a pure response in $\Lambda$: choose a response supplying that letter, with a fixed hidden tuple shared on the whole block. Isolated activity controls and, when needed, a signal control on that tuple force the letter in the failure request. In completion choose an active witness supplying the letter. For direct marks attach activity controls to each designated extremal tuple and fix the omitted terms false on the block; this rules out explanations of their high or low output by an inactive letter. If one position $e$ has no difference, orient the tree from that node. At every other node the resulting single true literal supplies the appropriate witness; at $e$ use the all-false witness. We describe completion for arbitrary increasing targets $R$ on the block and $R'$ on isolated rows.
\begin{enumerate}
\item For an external positive mark, use letter $A$ on the block, transmitting $x$. To each maximum attach an isolated test of its extra with a $y$-projection below that maximum and a private $x$-projection. In the failure request the test is positive; a difference forces $x=1,y=0$ at the maximum, so the test forces $T_x=1$. In completion take $x$ as the projected upward closure of all block positives, $y=R$ except $y=1$ at $w_e$. The possible excess ones of $x$ occur only at the matched maxima; at $w_e$ they are already covered by $P_e\subseteq Q_e$. At the tests take $(x,y)=(R',0)$ except at $e$, where both copy $R'$. The implication from that test to $w_e$ is satisfied.
\item For an external negative mark, use $O$ and transmit $y$. Attach a negative isolated test above the $x$-projection of its matched minimum. A difference forces $x=1,y=0$ at the minimum, hence $T_x=0$ at the test. In completion take $x=R$ except $x=0$ at $v_e$, and take $y$ as the projected upward closure of the positives at $v_e$. The only extra transmission is covered by $P_e\subseteq Q_e$. On tests outside $e$ take $(1,R')$; at $e$ copy $R'$ in both.
\item For a direct negative mark, use its response $A,x$ on the block and transmit $x$. A difference forces $x=1$ at both ends, hence $T_x=0$ at the maximum. Use the single-true or all-false witness at each maximum. Use the common predecessor at the other projections; any intermediate tuple lies between this predecessor and the witness above it. Set $y=R$ and $x$ to the projected upward closure of block positives. Wherever $x$ exceeds $R$, the letter is $A$, except possibly at $w_e$, where the inclusion makes the excess impossible.
\item For a direct positive mark, use its response $y,O$ and transmit $y$. A difference forces $y=0$ at both ends and $T_x=1$ at the minimum. Assign witnesses at the minima and their common successor at other projections. Set $x=R$ and $y$ to the projected upward closure of the positives with $T_x=0$. Only the designated omitted minimum can create an extra transmission, which is covered by the inclusion. All outputs equal $R$.
\end{enumerate}
These choices are increasing on the prescribed projected orders. In the direct negative construction set the omitted terms false by setting the corresponding hidden bits to one; the common predecessor can be raised in these coordinates without leaving the active interval. In the direct positive construction lower the common successor in the omitted coordinates, making them zero. For each hidden slot use a private copy of the marker system (unless the slot is fixed); the visible transmitter omits all $J$ copies. Match a variable of an edge incident to a designated node by copying the relevant maximum or minimum's hidden address at the other endpoint. At any intermediate row, a private projection at or above a designated maximum must equal that maximum's projection, since the row is below some maximal endpoint and all maximal endpoints in that private copy are incomparable (dually for minima). Each component is either the bound witness or the appropriate extremal witness; it cannot belong to a different extremum's private address. Thus convexity keeps all mixed tuples active. Nonadjacency of selected nodes and distinct types at a node allow all edge-address equalities simultaneously.

We explain the auxiliary tests and address realization more explicitly. Outside the block every row used for a test is globally isolated by a distinct binary label invisible to slots. For every tuple whose signal or clause is tested, including each designated extremal tuple of a direct mark, a pair of rows of the same response, with common hidden tuple and opposite requests, forces activity; their visibilities can be private and copy arbitrary requests in completion. To force a visible bit $1$ (respectively $0$) in a test use two further rows with the same other visible and hidden tuple and opposite requests. The first one's tested visible is below the desired projection (respectively the second above it); the two tested-visible projections may otherwise be incomparable. Monotonicity forces the first bit to $1$ and the second to $0$ at every parameter in the failure request. In completion choose a private active witness of a letter in which that bit is decisive, with the other visible fixed, and copy the two arbitrary requests into the tested visible. The constrained address has the required fixed value, so the comparison is preserved. Such a witness exists for both visible slots whenever there is a varying signal: its profile contains $A$ or $O$. Activity tests use the response of the tuple in question; signal tests use a positive request with $y=0$ or a negative request with $x=1$. In completion the other visible copies arbitrary requests. For fixed clauses from a retained ordinary or extra clause, test activity and, if necessary, the sign's signal; force the omitted literals false. A hidden one can be forced by taking a total projection. A hidden zero on type $h\in N$ can be forced by a test from a negative clause containing $-h$: give every other term of that clause a total address and test its domain or zero-fiber. Its single-true witness supplies an active completion when $h=0$. All other slots on this test are private. This zero-control introduces no further zero-control requirements. For a true fixed subclause in the oriented tree, its sole true literal extends to a witness for its full original clause. Consequently the same orientation satisfies the auxiliary tests when their targets are arbitrary.

To implement the addresses, distinct components of any slot's projection receive distinct total binary labels. Within a component, equality is by copying the private coordinates and a prescribed strict comparison is implemented by a private $u$-to-one coordinate. Copy on the two control rows the required marker coordinates of any linked visible; their other hidden addresses are private. A linking projection between a block endpoint and an isolate uses the visible reading all markers, so the comparison is confined to the indicated maximum or minimum. Global labels keep all separate blocks and isolates incomparable without changing local projections. Use a partial private guard at both visible slots, and at each hidden slot intended to be free; use total private coordinates at forced-one addresses. Frozen hidden bits are allowed to ignore the block. The allowed fresh-variable types can be chosen to be $S$ and the singleton hidden types, the latter with multiplicities zero.

For completeness, any convex set $V$ of such rows with increasing assigned responses $g_v$ can be implemented by a term. Add $p=0$ on $V$, seen by every slot and used as reference, and a private guard $\eta=u$ read by a visible. For each maximal $w\in V$ define $\Delta_w$ as the disjunction, over old coordinates $a$, of $a,\neg a,a\vee\neg a$ according as $w(a)=0,1,u$. It takes value one exactly outside $\downarrow w$. With $\sigma$ the tuple of slot terms, use
\[
 \eta\vee\neg\eta\vee
 \bigwedge_{w\in\max V}\Delta_w\vee
 \bigvee_{v\in V}\bigl(m_v\wedge g_v(\neg\sigma)\bigr).
 \tag{4.2}\label{eq:term}
\]
On $V$ the only monomials that can be one have indices below the current row, so monotonicity of the assigned responses gives precisely $g_v$ on the local choice bits, with baseline $u$; below $V$ but outside it no monomial is one, by convexity, and outside $\downarrow V$ the middle factor is one. Thus other rows have fixed output. The local choice representation supplies actual terms for all assignments. Replace $p$ by $\neg p$ in the external term, complement slots and then output to transfer K3 to LP; local term $\tau$ maps to $\neg\tau[\neg p/p]$. This involution preserves projection orders and totality. Active outputs differ also in designation.

All differences would satisfy the whole impossible tree. If any is missing, the orientation just described realizes every target, including the auxiliary isolates. Since $\mu(D_j)>\mu(D_{j-1})$ (pullbacks of upsets plus an upset genuinely depending on the new digit), the first failure is exactly $j$. All other multiplicities are zero. Since $j$ was arbitrary, the delay is infinite.
\end{proof}

\begin{proposition}[Fibonacci weight bounds]\label{prop:weights}
In the absence of (E) and (F), the finite weights satisfy
\[
 Q\le F_{r+2}\quad\text{for both-sign costs},\qquad
 Q\le F_{r+1}\quad\text{for either one-sign cost}.
\]
\end{proposition}
\begin{proof}
Let $B$ be the set of types with both signs reached by paid seeds and $U$ those with neither sign reached. In the induced graph on signs of $B$, taking opposites reverses the order on strongly connected components. Iteratively extract a minimal non-self-dual component $C$ and its opposite maximal component. Such a choice exists whenever non-self-dual components remain: a minimal self-dual component is maximal and isolated in the residual graph. Call the members of extracted minimal components initial, their opposites final; the remaining components are self-dual. Let $p$ be the number of initial literals, so $p\le r$. Start two counters $z_+,z_-$ at $(1,1)$ for both signs paid, or with one at one and one at zero for only one sign paid. At each new initial component set
\[
 u(C)=\max_{a\in C}z_{-\operatorname{sgn}(a)}
\]
before updating, and add $u(C)$ to the counter of each member's sign. Each addition is bounded by the opposite current counter: process a maximizing member and other members of that sign first, then the opposite sign. Starting from the indicated pair, after $p$ additions the maximum is at most $F_{p+2}$ or $F_{p+1}$, respectively, and the minimum at most the preceding Fibonacci number (induction on the sorted pair). Call the final maximum $M_0$.

Use $M_*=M_0$ if there is no self-dual component and $M_*=2M_0$ otherwise. Assign candidate bounds $u(C)$ to initial literals, $M_*-u(C)$ to their opposites, $M_*/2$ to self-dual literals; assign $M_*$ to a singly reached sign, zero to its opposite, and zero to both signs on $U$. These numbers satisfy \eqref{eq:weights}. Indeed a clause touching a type in $U$ has zero cost and all its terms of weight zero. A singly reached term forces all other terms to be unreached and its clause has zero cost. For other clauses each complementary pair sums to $M_*$; it suffices to check that the sum of terms plus cost is at most $M_*$. If a final term $\bar a$ occurs, the other reached terms have arcs to $a$ and are initial members of preceding or the same component. In the same-component case the cycle excludes paid cost and every third reached term by (E),(F); their two bounds sum to $M_*$. Otherwise the total contribution of preceding initial terms of the clause's sign plus its cost is at most $u(C)$, by the counter definition. If there are no finals, two self-dual terms lie in the same component and give the same cyclic argument. In the remaining case the total of initial terms plus cost is at most $M_0$, plus at most one self-dual term of weight $M_*/2$. This proves all inequalities. An existing self-dual component uses at least two types, since no arc joins the signs of one type directly. Thus $p\le r-2$ in that case, and the doubling is absorbed by two Fibonacci steps. Iteration from zero gives the stated bounds.
\end{proof}

\begin{proposition}[One-defect aggregation]\label{prop:aggregation}
In the spirit of one-tolerant powers for bounded obstructions \cite{larose}, let the weights be finite and $k>Q$ an integer. Assign $k$ Boolean models to any typed variables. There is a coordinatewise idempotent monotone aggregation preserving same-type orders, units, and each clause of cost $\delta_C$ true in at least $k-\delta_C$ models. For a literal $a$ with $m$ true inputs, set its output truth by the following rule:
\[
\begin{array}{c|c}
W_a=W_{\bar a}=0&\text{copy one common input}\\
W_a<W_{\bar a}&m>W_a\\
W_a>W_{\bar a}&m>k-1-W_{\bar a}\\
W_a=W_{\bar a}>0&\text{majority; ties copy the common input}.
\end{array}
\]
\end{proposition}
\begin{proof}
Opposite signs give complementary output bits. The rule is monotone and idempotent, including on zero-weight types. Suppose a clause is false after aggregation. If it touches a zero-weight type, \eqref{eq:weights} forces zero cost and zero weights for all its terms; they must all be false on the common input. For other clauses let a threshold denote the largest number of true inputs compatible with false output. For positive tied weights use $\lfloor k/2\rfloor$ as an upper threshold.

If every term is small ($W_a<W_{\bar a}$), the sum of thresholds is at most $Q-\delta_C\le k-1-\delta_C$, by \eqref{eq:weights}. If there is a large term $a$ then every other term is small, since $W_b\le W_{\bar a}<W_a\le W_{\bar b}$; the sum is at most $k-1-W_{\bar a}+W_{\bar a}-\delta_C$. If there is exactly one tied positive term $a$, all others are small and the bound is $\lfloor k/2\rfloor+W_a-\delta_C\le k-1-\delta_C$. Two tied positive terms must have the same weight by the reciprocal inequalities; then $\delta_C=0$, all other terms have weight zero. If $k$ is odd there are too few true occurrences; if even, each of the tied terms must be true exactly $k/2$ times, and both are false on the common input by the tie rule. The other zero-weight terms are false there too. In every case this contradicts the requisite number of good inputs.
\end{proof}
\section{The residual width and a matching lower bound}
\label{sec:lower}

Write
\[
 D_t=\{u,0,1\}^t,\qquad T_t=\{0,1\}^t,
 \qquad b_t=\left\lfloor\frac{2(t+1)}3\right\rfloor,
\]
where the order is the information order, and put
\[
 B_t=\binom{t}{b_t},\qquad
 w_t=2^{b_t}B_t,\qquad p_t=(2^{b_t}-1)B_t.
\]

\begin{lemma}\label{lem:width}
The width of $D_t$ is $w_t$. For any $\beta\in T_t$, the width of
$D_t\setminus\downarrow\beta$ is $p_t$. For $t\geq1$ the residual rank
of size $p_t$ is uniquely maximal, and it has rank $b_t$.
\end{lemma}

\begin{proof}
Rank is the number of determined coordinates. The full rank sizes
$W_t(j)=2^j\binom tj$ have a maximum at $b_t$, as follows from
$W_t(j+1)/W_t(j)=2(t-j)/(j+1)$. Choose the order of coordinates by a
uniform random permutation and the values of the successive
determined coordinates by independent fair bits. The resulting chain
meets each rank uniformly. Summing the probabilities of hitting an
antichain proves the asserted full width.

Coordinatewise bit swaps reduce the residual case to $\beta=0^t$:
the surviving words have at least one determined one. Their rank
sizes are $A_t(j)=(2^j-1)\binom tj$. For $1\leq j\leq t$, let $H_j$
have probabilities
\[
 \Pr(H_j=h)=\frac{\binom jh}{2^j-1}\quad(1\leq h\leq j).
\]
We claim that these variables admit a simultaneous coupling with
$H_j\leq H_{j+1}\leq H_j+1$. Indeed, on the common support, the
ratios of the probabilities for $H_{j+1}$ and $H_{j+1}-1$ to those
for $H_j$ are proportional, respectively, to
\[
 \frac{j+1}{j+1-h},\qquad \frac{j+1}{h+1}.
\]
The former is increasing, with extra mass at the right endpoint;
the latter is decreasing, with extra mass at the left endpoint.
In each case the mass differences change sign at most once.
This implies the two stochastic orders. Taking the quantiles of
all distributions at the same uniform random number proves the
claim.

Independently choose a uniform permutation of the coordinates, set
$H_0=0$, and determine the $j$th coordinate in that permutation to
be $H_j-H_{j-1}$. Conditional on $H_j=h$, every rank-$j$ word with
$h$ ones has equal probability by permutation symmetry; its
unconditional probability is $1/A_t(j)$. Thus this residual chain
also meets every nonempty rank uniformly. For any residual
antichain $\mathcal A$,
\[
 \sum_{a\in\mathcal A} A_t(\operatorname{rank}a)^{-1}\leq1.
\]
Consequently the width is the largest residual rank size.

For $1\leq j<b_t$, $W_t(j)$ is nondecreasing and $1-2^{-j}$
strictly increases, so $A_t(j)$ strictly increases. The ratio
\[
 \frac{A_t(j+1)}{A_t(j)}
 =\frac{t-j}{j+1}\left(2+\frac{1}{2^j-1}\right)
\]
strictly decreases with $j$. When $b=b_t<t$, it is less than one
at $j=b$, since
\[
 (3b+1-2t)(2^b-1)>t-b.
\]
Here $3b+1-2t\geq1$, and $2^b-1\geq b>t-b$; the cases
$b=t$ require no such comparison. For $t=0$ the residual poset
is empty. This establishes all assertions.
\end{proof}

\subsection{An alternating rooted tree of clauses}

Let $r\geq3$, and set $\alpha_i=+i$ if $i$ is odd and $\alpha_i=-i$
otherwise. A bar denotes the opposite signed literal.
Consider the homogeneous-sign typed clauses
\[
 \begin{aligned}
 C_i&=\{\bar\alpha_i\}\cup
       \{\alpha_j: j<i,\ j\not\equiv i\pmod2\}
 \quad(1\leq i\leq r),\\
 C_{r+1}&=\{\alpha_j:j\leq r,\ j\equiv r\pmod2\}.
 \end{aligned}
\]
For a positive clause $+J$ or a negative clause $-J$, respectively,
use the response
\[
 f_J^+(x,y,s)=x\wedge\left(y\vee\bigvee_{h\in J}s_h\right),
 \qquad
 f_J^-(x,y,s)=y\vee\left(x\wedge\bigwedge_{h\in J}s_h\right).
\]
Include also the responses $A=xy$ and $y$. This is a one-axis family
(with the same visible axis $x$ for every response). Every
hidden activity domain is full. For each of the displayed clause
responses, its extra clauses are the indicated clause and its
opposite unit clauses. In particular every hidden type occurs
negatively, so its nucleus has exactly $r$ types. Both visible
letters $A$ and $O=x\vee y$ are available, the latter by taking
all the hidden arguments of a negative response to be one.

The signed graph is acyclic: each arrow between distinct literals
in a clause points forward in
\[
 \alpha_1,\ldots,\alpha_r,\bar\alpha_r,\ldots,\bar\alpha_1.
\]
For a clause $C_i$, this follows from $j<i$ for its earlier literals;
for $C_{r+1}$ all its literals are in the first half of the list.
The opposite units create no arrows. The return paths required
by either obstruction $E$ or $F$ are therefore absent, and the
family has finite delay by Proposition~\ref{prop:transfer}.

Build a tree with root clause $C_{r+1}$. For each literal
$\alpha_j$ appearing at a node introduce a distinct child carrying
$C_j$, connected via its occurrence of $\bar\alpha_j$.
The corresponding edge has a Boolean variable of type $j$,
occurring only at its endpoints, with opposite signs. The types
at each node are distinct. Every edge contributes exactly one
true literal incidence, so all nodes cannot be satisfied: a tree
has one fewer edge than vertex. Conversely, for any chosen node
$e$, orient the tree away from $e$ and set the variables so that
the true literal of each edge belongs to its child. Then $e$ is
the only unsatisfied node, and each other node has exactly one
true literal.

The number $N_i$ of negative nodes in a subtree rooted at a
node of type $i$ satisfies
\[
 N_i=\mathbf1_{i\ \mathrm{odd}}+
       \sum_{j<i,\,j\not\equiv i\ (2)}N_j .
\]
Thus $N_1=N_2=1$, and subtraction of the recurrence two steps
earlier gives $N_i=N_{i-1}+N_{i-2}$ for $i\geq3$. The count of
all nodes obeys the corresponding recurrence with initial
values $1,2$. These counts also apply to the root (which has
no incoming edge). With $F_0=0,F_1=1$, set
\[
 M=F_{r+1}.
\]
The tree has $M$ negative nodes and $F_{r+2}$ nodes in all.

\subsection{A crown with one rigid maximum}

Distinguish a negative node, indexed by $*$, and label the others
$1,\ldots,m$ where $m=M-1\geq2$. Introduce marker coordinates
$A_1,\ldots,A_m$, $T_{i,h}$ for $i\in\{1,\ldots,m,*\}$ and
$1\leq h\leq r$, and $b$. An indicated marker is set to $1$ and
an omitted marker to $u$. Put $T_i=\{T_{i,h}:1\leq h\leq r\}$,
and define old-coordinate rows
\[
 v_i=\{A_i\},\qquad
 w_i=\{A_j:1\leq j\leq m,\ j\ne i\}\cup T_i,
 \qquad
 w_*=\{A_1,\ldots,A_m\}\cup T_*\cup\{b\}.
\]
Let the block consist of all intervals between comparable such
endpoints, including the endpoints themselves. It is
order-convex; its strict endpoint comparisons are exactly
$v_i<w_j$ for $i\ne j$ and $v_i<w_*$.
Use the response $A$ at every minimum, $f_{J_i}^-$ at the maximum
corresponding to negative clause $-J_i$ (including $*$), and $y$
at each intermediate row. They are monotone between comparable
rows since $A\leq y\leq f_{J_i}^-$ pointwise.

On this block station $x$ reads only $b$ among the markers,
and all its other old coordinates are total and constant.
Station $y$ reads every marker and has a permanently partial
private guard. Hidden station $h$ reads the markers $T_{i,h}$
and also has a permanently partial private guard.
All stations read a reference atom $p$ which is $0$ on the block.
Station $x$ is rigid precisely at rows with $b=1$ when the
parameter is total. Each hidden station sees either an empty
marker address or a one-hot address with exactly one marker
$T_{i,h}$ equal to $1$. These one-hot addresses are incomparable.
The empty address may always be assigned hidden bit zero.

For every positive node introduce a singleton auxiliary old row
with response $f_J^+$. At this row, for each incident variable
of type $h$, copy the hidden-$h$ address of the negative endpoint
of the corresponding tree edge; at all absent types take the
empty address. Distinctness of incident types and disjointness
of these hidden marker coordinates make the copies possible
simultaneously. Each positive row has its own two control rows,
both with response $A$. The controls have the same $x$ address,
different from the $x$ address of the positive row itself;
their $y$ addresses are incomparable, and the second is above
that of the positive row.

Here and below local addresses are actual projections of finite
old-coordinate words. For specificity, use distinct total
binary codes read by $x$ for the block, each positive row,
and each control pair; add a private guard of $x$ which is
total on the block and partial on the auxiliary rows. For $y$,
use distinct total codes for the block, each positive row
together with its second control, and each first control.
On the positive row and its second control copy all markers
read by $y$ and increase a separate private coordinate from
$u$ to $1$ at the second control. Take the same $b$ on both
controls so their $x$ addresses coincide. Hidden coordinates
on controls may for instance duplicate those of the associated
positive row, since the responses $A$ ignore them.
Finally additional total binary codes read by no station
make the block and every auxiliary row pairwise incomparable
in the global order. Extra coordinate values can be held fixed
on the entire block. These prescriptions attain exactly the
local comparisons used below; in particular hidden addresses
are still empty or one-hot, and $y$ faithfully sees the block
order. The set $V$ of old rows, consisting of the block and all
auxiliary rows, is convex.

\begin{lemma}\label{lem:crown}
With all other new-atom multiplicities zero, the above family
admits a context whose first failure as the common parameter
varies is
\[
 \ell_r=\min\{t\geq0:p_t\geq F_{r+1}-1\}.
\]
The first failure is minimal in the full product order on
multiplicities. This holds in both $K_3$ and LP, for either
exact-value or designation observation.
\end{lemma}

\begin{proof}
First work at the Boolean-response level. Let $R$ be an arbitrary
increasing set of requested high outputs on the block, and let
$P_i,Q_i,Q_*$ be its sections at $v_i,w_i,w_*$. Then
\[
 P_i\subseteq Q_j\quad(i\ne j),\qquad
 \bigcup_iP_i\subseteq Q_*.
\]
For a special failing request, on each positive auxiliary row
request high at every parameter, on its first control request
high, and on its second control request low. The high control
of response $A$ forces the common $x$ bit to one; the low
control then forces its $y$ bit to zero. Monotonicity transfers
this zero to the controlled positive row, so its high request
forces its positive tree clause. The hidden projection copies
make the shared tree-edge variables identical at both endpoints.

All the negative clauses are forced if
\begin{equation}\label{eq:crown-differences}
 P_i\setminus Q_i\ne\varnothing\quad(1\leq i\leq m),
 \qquad T_t\setminus Q_*\ne\varnothing .
\end{equation}
Indeed, for $a_i\in P_i\setminus Q_i$ the high request at $v_i$
forces $x=1$ there and hence at $w_i$ (same local address and
parameter). Its requested low output then forces the negative
clause. At $w_*$, a low request at $\beta\in T_t\setminus Q_*$
forces its clause because $x$ is rigid. Thus such a request
would satisfy every tree clause, which is impossible.

Condition~\eqref{eq:crown-differences} can hold for an increasing
$R$ if and only if $D_t\setminus\downarrow\beta$ has an antichain
of size $m$ for some total $\beta$. Necessity follows by choosing
the $a_i$ and $\beta$ as above. If $a_i\leq a_j$ for distinct
$i,j$, then $a_j\in Q_j$ by $P_i\subseteq Q_j$ and
upward closure; if $a_i\leq\beta$, then $\beta\in Q_*$.
Conversely, from $m$ incomparable $a_i$ outside
$\downarrow\beta$, take the upward closure of the pairs
$(v_i,a_i)$ in the block with parameters. It omits all
$(w_i,a_i)$ and $(w_*,\beta)$ and gives the required differences.

For sufficiency of coverage when any condition in
\eqref{eq:crown-differences} fails, write $U_0=\bigcup_iP_i$.
Copy the whole request $R$ into the $y$ bit on the block and
choose the $x$ high sets
\[
 X_u=U_0,\qquad X_1=U_0\cup T_t
\]
at the two respective values of $b$. They are increasing,
$X_u\subseteq X_1$, and respect the total rigidities.
If $P_e\subseteq Q_e$ choose the orientation away from the
negative node $e$; then the only failed negative clause is
that at $w_e$, and $X_u\subseteq Q_e$ by the endpoint
comparisons. If $T_t\subseteq Q_*$ instead, orient away from
$*$; then $X_1\subseteq Q_*$. Use the resulting tree assignment
for the one-hot hidden addresses, with zero at all empty or
unused addresses. At all negative maxima with satisfied clauses
the response is $y$. At the exceptional maximum the response
is $O$, and the corresponding containment ensures that it
still gives exactly the request. Intermediate rows have response
$y$, including those with $b=1$. At minima, $A$ gives precisely
$P_i$ since $P_i\subseteq X_u$.

This construction also completes any increasing requests on
the auxiliary rows, not just the special failing request used
above. All positive clauses hold in the chosen orientation.
On the positive row set $y=0$ and let $x$ copy the request,
giving exactly the desired output. On its controls set their
common $x$ bit to one and let each of their $y$ bits copy its
own request. The only required comparisons between these
different $y$ addresses go from the zero bit at the controlled
row to the second control, so all these choices are admissible.
The guards and local codes guarantee monotonicity on all
specified projections and avoid any unrespected rigidity.

For completeness, we now realize the Boolean responses and
the local choices by actual terms. Use the same reference $p$
at every station, put $p=0$ on all of $V$, and keep the
guard $\eta$ read by $y$ at $u$ on all of $V$.
The allowed fresh atom types are $S=\{x,y\}$ and the hidden
singletons, with all singleton multiplicities set to zero.
Write $m_v$ for the conjunction of the true atomic literals
at old row $v$. For an old word $w$, let $\Delta_w$ be the
disjunction which contains, for every old atom $a$, the
disjunct $a$, $\neg a$, or $a\vee\neg a$ according as
$w(a)=0,1,u$. Let $g_v$ denote its prescribed response,
regarded as a monotone min--max term; let $\xi$ denote the
tuple of syntactic station placeholders.
Use the single $K_3$ context
\begin{equation}\label{eq:crown-context}
 \eta\vee\neg\eta\vee
 \left(\bigwedge_{w\in\max V}\Delta_w\right)\vee
 \bigvee_{v\in V}\bigl(m_v\wedge g_v(\neg\xi)\bigr).
\end{equation}
The guard gives background value $u$ on $\downarrow V$.
Each $\Delta_w$ is one exactly outside $\downarrow w$,
so the large conjunction is one outside $\downarrow V$
and at most $u$ inside it. The monomial $m_v$ has value
one exactly at the refinements of $v$. If an old word is
below $V$ but outside $V$, no such monomial is one, by
convexity. Thus outside $V$ the output is fixed, either
$u$ or one. At any old word $v\in V$, the one-valued
monomials are precisely those indexed by predecessors of
$v$ in $V$, whose response is pointwise at most $g_v$.
Consequently the actual response is precisely $g_v$ on
the high/low bits at $v$ (a high bit replaces $u$ with
$0$ at the station, hence with one after negation).
All rows of $V$ are active in the actual section, even
when $x$ is rigid: at $w_*$, the nonempty hidden negative
clause can be satisfied by partial hidden stations, and
$y$ remains free. The allowed types simulate partial
coordinates when original responses are read, so no additional
original responses arise from rigidities.

To verify definability of the choices, on each station's
actual vocabulary extend its prescribed high (zero-valued)
addresses upwards, adjoining every total address with $p=0$.
There is no conflicting prescribed low address: the assignments
are increasing on the specified projection domain, and a
total address has no strict refinement. The resulting upset
$Z$ is disjoint from the upset $U=\{p=1\}$, and $Z\cup U$
contains all total addresses. For a finite vocabulary $Y$,
write $D(L)=\bigvee_{v\in L}m_v$ and
$M_Y=\bigvee_{a\in Y}(a\wedge\neg a)$.
The term
\[
 (D(U)\vee M_Y)\wedge\neg D(Z)
\]
has ones exactly on $U$, zeros exactly on $Z$ and value $u$
otherwise. This follows directly by considering compatibility
with refinements in the two upsets. It has the same
designation as the reference $p$ and makes exactly the prescribed
choices. The same representation gives each admissible global
request: take the upset of required ones (including the fixed
ones outside $\downarrow V$), and use $D(U')\vee M_Y$.
Every remaining global address is partial, since on
$\downarrow V$ the guard $\eta=u$. Thus it takes value $u$
on every address not belonging to $U'$.

It follows that the Boolean necessity and sufficiency proved
above are both exact-value and designation statements for
actual terms in $K_3$. For LP, replace a local term $t(p)$
by $\neg t(\neg p)$ and the context $G(p,\xi)$ by
$\neg G(\neg p,\neg\xi)$ (here other arguments are unchanged).
This is an involution preserving the information order and
totality, and the designation condition becomes that of the
unchanged LP reference $p$. Outputs $u,1$ become $u,0$,
which again differ for both observations.

By Lemma~\ref{lem:width}, a failing request exists exactly when
$p_t\geq M-1$. Below this threshold every increasing request
misses at least one condition in~\eqref{eq:crown-differences}
and is realizable by the preceding construction. All other
multiplicities are zero, so the first failure is minimal in
the full product order.
\end{proof}

\begin{remark}[A concrete effect of total rigidity]
Use the star with one positive clause $+\{1,\ldots,12\}$ at the centre and the twelve negative unit clauses $-\{i\}$ at the leaves. Its signed graph has only forward positive-to-negative arrows; it has finite delay. Omitting any negative node gives the same single-true orientation and the clause responses used above. With a nonrigid crown (one minimum and one maximum per negative node, no special maximum, and $x$ always partial), the identical endpoint argument requires an antichain of twelve words. The first failing level is $3$, since $w_2=4$ and $w_3=12$. With one rigid maximum as in Lemma~\ref{lem:crown}, eleven words avoiding the ideal of a total are necessary. As $p_3=9$ and $p_4=28$, the first failing level is $4$. This is a distinction between the first failures of two particular contexts, not a claim that the extremal formula of Theorem~\ref{thm:A} already holds at $r=12$.
\end{remark}
\section{The upper bound}\label{sec:upper}
Assume (E) and (F) are absent; finite-delay families satisfy this by Proposition~\ref{prop:transfer}. Use the base and path system of Section~\ref{sec:transmission}.

\begin{lemma}[Short certificates]\label{lem:short-certificates}
If the base is impossible, a reachable contact contradicts a constant signal, a positive reachable contact is globally below a negative reachable contact, or a positive reachable contact is globally below a row with effective rigidity at $x$ in its negative copy, a failure is witnessed at every $t\ge5$.
\end{lemma}
\begin{proof}
In the last two cases the respective hidden constraints imply $1=p_x(v)\le q_x(w)=0$, by monotonicity; for a row effectively rigid at $x$ its partial signal $T_x$ is forced to zero by the base. The other cases are immediate inconsistencies of the base or of a single contact. Hence at most two paths suffice in addition to the base. Choose shortest paths. If within one path two nonsource visits are already globally ordered in the forbidden positive-negative direction, truncate just when the first such pair is completed; the truncated path alone gives a contradiction and the last visit is an endpoint. This leaves no ordered positive-negative pair of internal visits within any retained path.

Use two determined bits giving different group addresses for the positive half of the base, the negative half, and at most two paths. In a path use two more coordinates to protect its endpoints as follows. To protect a positive endpoint give that copy bit $1$, every other positive $u$, and each negative bit $0$ if globally above the protected copy and $1$ otherwise. To protect a negative endpoint give it $0$, every other negative $1$, and every positive bit $1$ if globally below that endpoint and $u$ otherwise. Each necessary arc is preserved because an $E_i$ arc never links globally ordered endpoints in the positive-to-negative direction. An unused protection coordinate may be set to $1$ throughout its group. The last coordinate is $u$ on positives and partial negatives, and $1$ on negatives requiring a total parameter; all their other coordinates have been chosen determined. In the two base groups use arbitrary determined protection coordinates. Every forbidden comparison within a path is prevented by one endpoint coordinate or by absence of an internal pair, and different groups are incomparable. Extra coordinates may be fixed identically at zero. This encodes the contradiction.
\end{proof}

Assume henceforth that none of the short-certificate cases occurs. In particular $\Omega$ is satisfiable. A negative row effectively rigid at $y$ has constant $T_y=0$ under $\Omega_0$ and negative letter $x$; at effective rigidity of $x$ it has the extra constraint $T_x=0$ and negative letter $y$. If both visibles are effectively rigid then $\Omega$ would require both $p_v(11)=1$ and $p_v(11)=0$. Thus the additional constraints in $\Omega\setminus\Omega_0$ are just the $T_x=0$ constraints; throughout this section call them total constraints. All positive contacts are interpreted with partial letters. A negatively received $X$ at a row effectively rigid at $y$ would be a short-certificate contradiction; a negative copy effectively rigid at $x$ is already a source and is not an internal visit of a shortest path. Its received contact, if any, is constant and does not have to be selected. We may therefore take every nonsource negative visit at a partial word. A negative source normally requires a partial word if $p_y=1$; if $p_y=0$ but $q_y=1$ it needs a total word at effective rigidity of $x$. Its low output and rigid $x=1$ then enforce $T_x=0$ and $Z=1$ directly.

\subsection{Counting the selected constraints}
Suppose first that both letters $A$ and $O$ are available. Add all reachable contacts and all total constraints to $\Omega_0$. Their union is inconsistent. Delete constraints until a minimal inconsistent family relative to $\Omega_0$ remains, with one witness to satisfiability after deleting each selected constraint. Omit a condition only if it is redundant relative to this reduced base and the other selected conditions (in particular, a condition constant only under $\Omega$, rather than $\Omega_0$, is not automatically omitted). Write $n_+,n_-$ for the selected positive and negative constraints, counting $z$ selected total constraints among $n_-$. Each selected positive contact imposes the full $T_x=1$ fibre and each selected negative contact or total constraint imposes the full $T_x=0$ fibre, in addition to activity. Thus all their extra clauses are external marked clauses of their own sign.

By Propositions~\ref{prop:weights} and~\ref{prop:aggregation}, paying marks of both signs bounds the number of selected constraints by $F_{r+2}$: otherwise aggregate the models of more than $F_{r+2}$ distinct single deletions, preserving the fixed base and every selected extra clause, which can fail in at most one input. When paying only one sign and aggregating just its deletion witnesses, the other sign's constraints hold in every model. The same argument bounds each sign by $F_{r+1}$. With $M=F_{r+1}$ we have
\begin{equation}\label{eq:upper-counts}
\begin{gathered}
 n_+\le M,\quad n_-\le M,\quad n_++n_-\le F_{r+2},\\
 \#\{\text{negative path endpoints selected}\}\le M-z.
\end{gathered}
\end{equation}
For each selected path contact choose a shortest path from a source in the complete-base graph. This path also proves the same contact under $\Omega_0$: all nonsource visits use the partial response, and a negative source requiring a total word enforces its own total constraint independently of the selected family.

After collecting the paths starting at a total source separately, call a remaining path \emph{direct} when its first receiver is itself a source; minimality of the path means that it ends there. Other paths are called nondirect (their first receiver may also be the terminal contact). On their first arcs the partial $y$-signals are
\[
\begin{array}{c|ccc}
&\text{source}&\text{direct receiver}&\text{nondirect receiver}\\ \hline
+\ \text{to}\ -&0&1&0\\
-\ \text{to}\ +&1&0&1.
\end{array}
\]

\begin{lemma}[Simultaneous source displacement]\label{lem:upper-shift}
A positive initial source can be refined within the active rows, preserving its $x$-projection and $p_y=0$, so that every active row above it with $p_y=0$ has exactly the same coordinates exterior to $x$. Dually, a partial negative source can be moved downwards preserving its $y$-projection and $p_y=1$, so that every active row below it with $p_y=1$ has the same exterior to $y$. All the original first arcs are preserved.
\end{lemma}
\begin{proof}
For the positive source write the base row as $(a,c)$, with the $x$-projection first. Choose it maximal among refinements with that projection and signal. If $(a,c)\preceq(a',d)$ with both rows of signal zero, then $(a,d)$ is intermediate, hence active by convexity. Evaluating the signals with the same hidden model of $\Omega$ shows, by global order and isotonicity, that the intermediate row still has signal zero. Maximality gives $c=d$. The original arc is preserved because the projection is unchanged and moving up cannot create a global comparison with the old receiver. The dual uses a minimal coarsening and the constant signal one. This argument applies to all source copies separately, and to comparisons with every active row (not only other moved copies).
\end{proof}

For each direction group direct paths having equal exterior of their moved source. No source in such a group can be compared globally in the forbidden direction with a receiver in the group: the exterior of that source is precisely the exterior of the receiver's own source, and the original $E_i$ edge with ordered projections exhibits the missing exterior comparison. If $a_+,a_-$ count these direct classes according to the starting sign, then
\begin{equation}\label{eq:upper-direct}
 a_+\le M-z,\quad a_-\le M,\quad a_++a_-\le F_{r+2}.
\end{equation}
For nondirect paths of one fixed starting sign, injectively label the exteriors of their first-arc sources and receivers with binary strings of length $r+1$. There are at most $2F_{r+2}\le 2^{r+1}$ exteriors. Choose as colour a differing bit position of the source and receiver labels, together with the source bit. There are at most $2r+2$ colours for each direction. Within a colour a forbidden global comparison between a first source and a first receiver would force their exteriors equal by Lemma~\ref{lem:upper-shift} and the signal table, contrary to the chosen bits.

\subsection{The four-rank encoding}
Set $t=\ell_r$ and $b=b_t$, initially assuming $r\ge300$. Choose $k,j$ with $k-j=2$, taking $k=b$ if $a_+\ge a_-$, otherwise $j=b$. Encode the two vertices of each first arc by the same word:
\[
\begin{array}{c|c|l}
\text{starting sign and path}&\text{rank}&\text{assignment}\\ \hline
+\ \text{nondirect}&k+1&\text{one of two words of its colour}\\
+\ \text{direct}&k&\text{a distinct word per class}\\
-\ \text{direct}&j&\text{a distinct word per class}\\
-\ \text{nondirect}&j-1&\text{one of two words of its colour}.
\end{array}
\]
If a selected total constraint occurs on a row with $p_y=1$, choose all positive direct words outside $\downarrow 0^t$. In that case $z\ge1$, so only $M-1$ such words are required. No analogous restriction on negative direct words is needed. For each nondirect colour reserve a distinct support at the stipulated rank and two complementary words on it, each containing both determined digits. Different supports ensure words of different colours cannot agree. For a first negative receiver on a nondirect positive path, by Lemma~\ref{lem:upper-shift} there is at most one positive direct class whose source lies below it globally, because both rows have $p_y=0$. The one direct word cannot lie below both complementary candidates, whose only common predecessor is $u^t$. Choose the safe candidate separately for each first arc. Dually, a first positive receiver on a nondirect negative path can lie below sources in at most one negative direct class; its two complementary candidates have no common refinement. Choose a safe one.

After the first arc, use a single word of intermediate rank $k-1=j+1$ on all remaining visits of each nondirect path. On a positive-start path delete two determined digits from its first word; on a negative-start path determine two further digits. The arc from the second to the third visit has the required order, and all later words on the path agree. For each selected total constraint with $p_y=1$ use $0^t$. For each selected total constraint or total-start source with $p_y=0$, choose either $0^t$ or $1^t$ separately: at most one positive direct class has a source globally below it (Lemma~\ref{lem:upper-shift}), and that class's positive-rank word cannot precede both totals. Nondirect positive words are mixed, and precede neither. On a path starting at a total source put a single restriction of its total word of rank $k-1$ on every subsequent visit. In the reduced base use a fixed mixed word of rank $t-1$ on positive rows and $u^t$ on negative rows; these impose exactly the two equations of $\Omega_0$.

We verify every possible cross comparison. Positives of the reduced base have rank $t-1>k+1$ and are mixed, so cannot lie below the partial path negatives or either total; no positive has rank zero. A positive contact (any nonsource positive visit) is not globally below a negative contact or a used total-source or total-constraint row, by exclusion of the short cases. A positive path word can lie below a partial negative source of rank at most $j$ only if it is on a first arc starting negatively: interior words have rank $j+1$, while positive-start paths use higher ranks. At equal ranks, direct-class grouping and nondirect colouring prevent forbidden comparisons; from rank $j-1$ to $j$ the chosen complementary candidate prevents them. Conversely a positive initial source of rank at least $k$ can lie below a partial path negative only on a first arc starting positively. Equal ranks and the possible increase from $k$ to $k+1$ are protected by the same constructions. Positive initial sources against total negatives are protected by the separate total selection and avoidance of $\downarrow0^t$. This exhausts the pairs, since every path copy other than its source is a contact. The required arc orders hold by the assignments. Therefore a realizing substitution would satisfy $\Omega_0$ and every member of the inconsistent selected family, a contradiction.

It remains to show that the words exist. Since $t\ge h_{300}=134$ and $\varphi^{r-1}\le M\le w_t\le3^t$, we have $r\le3t$ since $\log_3\varphi>7/16$ and $t\ge134$. The modal rank $b$ provides $w_t\ge M$ words, or $p_t\ge M-1$ after exclusion of the ideal of a total. The smaller of the two direct class counts is at most $F_{r+2}/2\le5M/6$ (use $F_r/F_{r+1}\le2/3$ for $r\ge3$). The lesser adjacent ratios over the two steps from $b$ out to $b+2$ and $b-2$, respectively, are bounded below by
\[
 \frac{2(t-b-1)}{b+2}\ge\frac{2t-10}{2t+8},\qquad
 \frac{b-1}{2(t-b+2)}\ge\frac{2t-3}{2t+12}.
\]
Both exceed $0.93$ for $t\ge134$ since $2t/3\le b\le(2t+2)/3$. Even after excluding the ideal, the secondary rank has capacity at least $0.93^2(1-2^{-(b-2)})w_t>5w_t/6$. The nondirect ranks are between $2$ and $t-2$, hence each offers at least $\binom{t}{2}>6t+2\ge2r+2$ supports. All these conditions are independent of the number of base rows and the lengths of paths.

\subsection{The one-letter families and the small initial range}
If either $A$ or $O$ is missing, we need only a much coarser bound. We give the proof to avoid imposing an unstated restriction to the two-letter case. For this part select a minimal inconsistent family of reachable contacts relative to the complete base $\Omega$ (all its constraints will be enforced). Put $L=\max(2,H^*)$, where $H^*=Q$ is the bound obtained by paying both signs as in Proposition~\ref{prop:weights}. Thus $L\le F_{r+2}\le2^r$ for $r\ge 1$. The argument below uses the column aggregation of Proposition~\ref{prop:aggregation}.

\begin{lemma}[One-sided selection]\label{lem:one-sided-selection}
Given $n\ge L+2rs+2$ models of the base and $s$ fixed active rows, one can select $k>L$ of the models, with $k$ odd and with distinct indices, such that replacing any selected input by a copy of another selected input never causes an aggregated bit on those rows to decrease, except on types with two zero weights. Alternatively one can ensure that no such bit increases.
\end{lemma}
\begin{proof}
Let $a=W_{+i}$ and $b=W_{-i}$ be the weights of a column and $m$ its number of ones among $k$ selected inputs. To prevent a drop in a single replacement it suffices to avoid $m=a+1$ if $a<b$, $k-m=b$ if $a>b>0$, and $2m-k=1$ if $a=b>0$ (for odd $k$ the latter rule is majority). If $a>b=0$ the output one requires unanimity, hence is automatically stable under internal replacements. For each of the at most $rs$ relevant columns form the affine polynomial given by the difference of the two sides of the equality to be avoided in the selection indicators $\xi_1,\ldots,\xi_n$; each has nonzero constant term. Multilinearize the product modulo $\xi_i^2=\xi_i$. It still has degree at most $rs$ and nonzero constant term. Its mean on subsets of cardinality $k$ is a polynomial in $k$ of degree at most $rs$, because a monomial of degree $d$ has mean $\binom{k}{d}/\binom{n}{d}$; the mean at zero is nonzero. There are at least $rs+1$ odd integers in $(L,n]$, so the polynomial is nonzero at some such $k$, and some subset of that cardinality avoids all the equalities. For the other direction count zeros and interchange the two weights. Types with both weights zero will be copied from a common input chosen later.
\end{proof}

\begin{lemma}[Few residual endpoints per collection of rows]\label{lem:one-letter-endpoints}
In the absence of $O$, at most $L+2rs+1$ selected negative contacts have their endpoints globally above at least one of $s$ prescribed active rows. In the absence of $A$ the corresponding bound holds for positive endpoints below at least one of $s$ prescribed rows.
\end{lemma}
\begin{proof}
Suppose first $O$ is missing and the bound is exceeded. Take the deletion models for these $n$ contacts, and apply Lemma~\ref{lem:one-sided-selection} in the nondecreasing direction. Their aggregate preserves the complete base and every selected contact not among its $k$ input deletions. Since the selected family is inconsistent, it violates one deleted contact at a row $w$ globally above one of the $s$ prescribed rows $v$. The violated nonconstant signal is $T_x=0$ in profile $A,x$; let $d$ be the index of its defective input. The output at $w$ has $T_x=1$. Among its ones choose an inclusion-minimal hitting set of the positive extras of that response. No state in the zero fibre contains this set: under activity, all the positive extras force the one fibre. Thus the set contains the support $J$ of a negative extra (not an ordinary clause, since the current output is active). Each $i\in J$ occurs in a positive extra by minimality, and so $-i$ is reached from a paid singleton mark (because $A$ is available). If $|J|\ge2$, the negative clause $-J$ reaches also every $+i$. In particular no $i\in J$ has two zero weights.

Choose the common input copied on the zero-weight types to be one of the good inputs (different from $d$); use this same input in every internal replacement considered below. The falsehood of $-J$ persists. The input $d$ is all false on $-J$, since otherwise the fixed-clause aggregation guarantee would preserve it. For $|J|\ge2$, all the thresholds on the literals of $-J$ are positive. Their sum is at most $k-1$ for odd $k$ by the threshold inequalities (or the proof of Proposition~\ref{prop:aggregation} with cost zero). There are $k-1$ good inputs, each with a true term, and the number of true occurrences of each term does not exceed its threshold. Hence each good input has exactly one true term, and each threshold is saturated. Replacing $d$ by a copy of an input with the particular true term gives an aggregate in which just that term is true on $-J$. Such an input exists for each term because its threshold is positive. All the inputs of this modified aggregate satisfy $T_x=0$, so its output is in the zero fibre by the fixed-clause preservation guarantee. For a singleton clause any good replacement suffices. The unmodified aggregate at $w$ supplies the all-false witness.

The initial aggregate $s_v$ at row $v$ is a common predecessor of all these witnesses, by the one-sided selection on $v$, preservation of the hidden orders, and the common unchanged choice on zero-weight types. It is active for the response at $w$: writing $s_w$ for the original aggregate at $w$, we have
\[
 f_w(11,s_v)\ge f_v(11,s_v)=1,\qquad
 f_w(00,s_v)\le f_w(00,s_w)=0.
\]
Consequently the entire negative extra $-J$ is a direct mark, so paying both signs preserves it even with one defective input, contradicting its falsehood. The dual minimizes zeros meeting the negative extras, constructs the corresponding positive-mark witnesses, and takes the common active successor supplied by the nonincreasing selection. This proves both bounds.
\end{proof}

We now group the path beginnings using only $D_1=14r+16$ groups if one letter is missing. Total-start paths are set aside throughout. Suppose $O$ is absent. The positive contacts are external. In the complete-base selection there are at most $F_{r+2}$ external contacts, by aggregation of their deletion models. (All the nonselected contacts and the base constraints are preserved.) Their nondirect paths have at most $4r+4$ groups by the binary-colour construction following Lemma~\ref{lem:upper-shift}. The direct paths have a single group: a nonconstant direct contact can only be positive, with receiver requiring $p_x=1$ and negative source with $q_y=1$ and $q_x=0$ under $\Omega$ (there is no $O$). If any of these positive receivers lies globally below any such negative source, its contact contradicts the base, and the short-certificate construction works with just that path and the base. Otherwise no forbidden comparison within this group exists.

Every remaining nonexternal contact is negative. Its shortest path takes a single step from a positive source, with negative receiver of $p_y=0$: any intermediate positive nonsource would have letter $y$, since $O$ is missing, and would contradict a received $Z$. Nonsource effective rigidities have already been excluded. For these steps, as long as a source is globally below more than $4r$ remaining endpoints, record that source and remove the corresponding endpoints. If $s>0$ sources have been recorded and $n$ endpoints removed, then Lemma~\ref{lem:one-letter-endpoints} gives $4rs<n\le L+2rs+1$; hence $n<2L+2$. Apply the same displacement and colour method to the removed steps. Their $2n$ exterior labels need at most $r+3$ bits since $L\le2^r$, giving at most $2r+6$ groups. On the remaining steps create an undirected edge for every forbidden global comparison from a source to another receiver. The underlying directed comparisons have outdegree at most $4r$ and the induced subgraphs therefore have average degree at most $8r$. Greedy deletion of a lowest-degree vertex gives a colouring with at most $8r+1$ colours. Each group has no forbidden global pair within its first arcs. In total the number of groups is bounded by $1+(4r+4)+(2r+6)+(8r+1)\le D_1$.

If $A$ is absent the argument reverses: the nonconstant direct contacts are negative with positive source of $p_y=0,p_x=1$ under the base; a forbidden ordered comparison contradicts the base and a single contact. The nonexternal positives can only be reached by a single step from a negative source (an intermediate negative nonsource would have letter $x$ and contradict a received $X$). The dual of Lemma~\ref{lem:one-letter-endpoints}, with sources globally above positive endpoints, gives exactly the same group bound. If both letters are missing no signal varies and short certificates suffice.

For this one-letter case, and for the two-letter case when $50\le r<300$, the following two-rank encoding suffices. In the latter case use the complete base and the minimal selection of variable contacts relative to it, and treat direct paths individually. Their counts satisfy $a_+,a_-\le M$ and $a_++a_-\le F_{r+2}$ by the signed aggregation argument. Nondirect paths use at most $4r+4$ groups; we allow $D_2=4r+10$ additional groups. Put $D=D_1$ in the one-letter case (with $a_+=a_-=0$), and $D=D_2$ in the two-letter case.

Use adjacent ranks $k,k-1$ with $k=b_t$ or $b_t+1$. Assign the larger direct count to the modal rank. A word is usable if it has at least two zeros and at least two ones. The number of usable words at rank $i$ is
\[
 C_t(i)=(2^i-2i-2)\binom ti.
\]
For every additional group reserve a pair $\beta\prec\alpha$ of words at ranks $k-1,k$: choose a usable $\alpha$ with first coordinate zero and replace that coordinate by $u$. This is an injective pairing and yields $kC_t(k)/(2t)\ge C_t(k)/4$ pairs, since $k\ge t/2$. Both members are mixed, though $\beta$ need not be usable. A positive-start group uses $\alpha$ on both first-arc vertices and $\beta$ on all subsequent visits; a negative-start group uses $\beta$ on its first arc and $\alpha$ on subsequent visits. All pairs are disjoint within each rank. Direct paths treated individually use separate usable words of the corresponding rank, avoiding reserved words. It is sufficient that
\begin{equation}\label{eq:coarse-capacity}
 C_t(k)\ge 4D,\qquad C_t(k)\ge a_++D,\qquad C_t(k-1)\ge a_-+D.
\end{equation}

To encode the complete base use $01^{t-2}u$ on positives and $0^t$ or $0^{t-1}u$ on negatives according as a total or partial word is required. On the set-aside total-start paths use $1^t$ at their initial negative source and $1^{t-1}u$ thereafter. Every other path word is mixed, so cannot lie below these special negative words; the special positives have rank $t-1>k$. The remaining special comparisons are separated by the leading digits, or (within the total-source group) excluded by the short-certificate criterion. Among ordinary path copies a positive initial source has rank $k$ and a negative initial source rank $k-1$, so only equal-rank identical-word pairs are dangerous; these are confined to the first-arc vertices of a single group and are ruled out by the grouping. Pairs of contacts are globally separated by the exclusion of short certificates. This proves the feasibility of the coarse encoding under \eqref{eq:coarse-capacity}.

For $r\ge50$, at $t=h_r$ we have $t\ge24$. At each of the ranks $b_t,b_t\pm1$ the full rank size is at least $(16/19)w_t$ (insert each of the three residues of $t$ modulo three into the consecutive-rank ratios). All these ranks are at least $15$, so the corresponding $C_t(i)$ is at least $(16/19)(1-32/2^{15})w_t>0.84w_t$. The inequality $M/150>4(14r+16)$ holds at $r=50,51$ and thereafter by the Fibonacci recurrence. It implies \eqref{eq:coarse-capacity} in the one-letter case for every $r\ge50$. In the two-letter case the smaller direct count is at most $5M/6$; the same inequality supplies the secondary rank and pair reserves. For the 250 values $50\le r<300$, exact integer arithmetic verifies
\begin{equation}\label{eq:small-margin}
 w_{h_r}-M\ge (2b_{h_r}+2)\binom{h_r}{b_{h_r}}+4r+10.
\end{equation}
This supplies the main rank $C_t(b_t)\ge M+D_2$, hence all inequalities \eqref{eq:coarse-capacity}; it also implies $\ell_r=h_r$ in this interval. A reproducing integer loop is given in the computational section. For $r\ge300$ the four-rank construction instead applies to all families with both letters at $t=\ell_r$. Thus every failing section of every finite-delay family with nucleus size $r\ge50$ fails at level at most $\ell_r$. No product-order minimal failure can have its $S$-coordinate larger than this value. This proves the upper bound.

\begin{remark}[Bounded direction of transfer]\label{rem:bounded}
For $r=0$, normalized hidden bits are fixed, and there are no variable contacts; short certificates give a finite bound. For a fixed nonzero core, the same short certificates and two-rank encoding yield a finite uniform bound whenever (E) and (F) are absent: the group bounds and direct counts are finite constants depending only on the core, while $C_t(b_t)$ and its adjacent-rank values tend to infinity. Use the complete base and choose $t$ sufficiently large. This proves the bounded direction of Proposition~\ref{prop:transfer}, independently of the exact small-core threshold.\end{remark}
\section{The exceptional interval and its separation}\label{sec:arithmetic}
\subsection{The threshold identity}
Appending a determined bit to every word of a largest antichain gives $w_{t+1}\ge2w_t$; appending a one gives $p_{t+1}\ge w_t$ by Lemma~\ref{lem:width}. Also $p_t=w_t-B_t$ and $B_t\ge1$. Thus $h_r\le\ell_r\le h_r+1$, and the exceptional case is exactly
\[
 p_{h_r}<M-1\quad\Longleftrightarrow\quad 0\le w_{h_r}-M\le B_{h_r}-2.
\]
The strict inequality versus $M-1$ is important; the endpoint $w_{h_r}-M=B_{h_r}-1$ is not exceptional.

For orientation, $w_t=\Theta(3^t/\sqrt t)$ by Stirling's formula at $b_t=2t/3+O(1)$. The same asymptotic order holds for $p_t$, so $\ell_r=r\log_3\ph+\tfrac12\log_3r+O(1)$.

\subsection{A gap principle}
We prove the separation part of Theorem~\ref{thm:B}, using the finite arithmetic certificate in Section~\ref{sec:computation} only to exclude indices $\le10^6$.

Suppose $r<s$ satisfy \eqref{eq:exception}. Write $t=h_r$, $u=h_s$, $a=s-r\ge1$, and $w_u/w_t=N/D$ in lowest terms with $N,D>0$. By the exceptional inequalities,
\[
 1-2^{-b_t}<\frac{F_{r+1}}{w_t}\le1,
 \qquad 1-2^{-b_u}<\frac{F_{s+1}}{w_u}\le1.
\]
Since $u\ge t$ and $b_u\ge b_t$, the quotient of the two error factors differs from one by at most $2\cdot2^{-b_t}$ for $b_t\ge1$. Binet's formula gives
\[
 \frac{F_{s+1}}{F_{r+1}}=\ph^a
 \frac{1-(-\ph^{-2})^{s+1}}{1-(-\ph^{-2})^{r+1}}.
\]
The factor on the right differs from one by at most $3\ph^{-2(r+1)}<2^{-b_t}$: indeed $t\le r+1$ since $w_k\ge2^k$ and $F_{r+1}\le2^r$, and $\ph^2>5/2$, so $3(2/\ph^2)^{r+1}<1$. With $r>10^6$ these estimates imply
\[
 \left|\frac ND-\ph^a\right|\le4\ph^a 2^{-b_t},
 \qquad \frac ND\le2\ph^a.
\]
The algebraic integer $N-D\ph^a$ has nonzero integer norm (the two conjugates of $\ph^a$ are distinct for $a\ge1$). The other conjugate of $\ph$ is $-\ph^{-1}$. Hence
\begin{equation}\label{eq:norm}
 1\le D^2\left|\frac ND-\ph^a\right|
 \left|\frac ND-(-\ph^{-1})^a\right|
 \le 16D^2\ph^{2a}2^{-b_t}.
\end{equation}

Assume for contradiction that $a\le r/19$. Set $c=\log_3\ph$, $m=\lfloor t/3\rfloor$, $n=\lfloor u/3\rfloor$ and $q=n-m\ge0$. Use $7/16<c<11/25$ and $\log_2\ph<7/10$: the bounds $1618/1000<\ph<1619/1000$ follow from $x^2-x-1$, and raising the rational endpoints to powers $16,25,10$ verifies the three estimates. The rank sum and the maximal rank at $u-1$ give
\[
 3^t\ge F_{r+1}\ge\ph^{r-1},\qquad
 3^{u-1}/u\le w_{u-1}<F_{s+1}\le\ph^s.
\]
Consequently $c(r-1)\le t\le u<cs+1+\log_3u$. In particular $u\le s+1<2r$. For $r\ge10^6$ we have $\log_3(2r)+4<r/20000$ (at $10^6$ the bound holds since $3^{46}>2\cdot10^6$; the right side increases faster thereafter). Therefore
\begin{equation}\label{eq:range}
 b_t\ge0.29r,\qquad n\le0.155r,\qquad q\le r/129.
\end{equation}
For the third bound use $3q\le u-t+2<c(a+1)+3+\log_3u$ and $(11/25)/19+1/20000<3/129$. The first two bounds follow from $b_t\ge2t/3$ and $u< (11/25)(20r/19)+r/20000$.

To bound $D$, first replace $t,u$ by their nearest lower multiples of three. Each of the at most four adjacent-width ratios, or its inverse, has numerator and denominator at most $2r$, because $u<r$ and the ratios are
\[
 \frac{w_{i+1}}{w_i}=
 \begin{cases}
 (i+1)/(i+1-b_i),&b_{i+1}=b_i,\\
 2(i+1)/(b_i+1),&b_{i+1}=b_i+1.
 \end{cases}
\]
At the multiples of three we have the exact identity
\[
 \frac{w_{3n}}{w_{3m}}=
 \frac{12^q\prod_{i=1}^{q}(3m+3i-1)(3m+3i-2)}
 {(2n)!/(2m)!}.
\]
The numerator is divisible by $(q!)^2$: for any prime power $p^k$ with $p\ne3$, each progression of length $q$ contains at least $\lfloor q/p^k\rfloor$ multiples; for $p=3$, the factor $12^q$ provides at least $2v_3(q!)$ powers because $2\sum_{k\ge1}\lfloor q/3^k\rfloor\le q$. The denominator is also divisible by $(q!)^2$, since its quotient by this number is
$\binom{2n}{2q}\binom{2q}q$. Thus
\[
 D\le(2r)^4\binom{2n}{2q}\binom{2q}q
 \le(2r)^4(2en/q)^{2q}
\]
with the last factor defined as one if $q=0$. The elementary estimate $\binom{h}{k}\le(eh/k)^k$ follows from $k!\ge(k/e)^k$ (integrate $\log x$); $\binom{2q}q\le4^q$. After replacing $n$ by $0.155r$, the expression $q\log(2e\cdot0.155r/q)$ increases for $0<q\le r/129$. Since $2e\cdot0.155\cdot129<110<2^{6.8}$, we obtain
\[
 \log_2D\le4\log_2(2r)+\frac{13.6}{129}r.
\]
(The numerical bound uses, for instance, $e<11/4$ and $110^5<2^{34}$.) Taking base-two logarithms in \eqref{eq:norm}, dividing by $r$ and using \eqref{eq:range} yields
\[
 0.29\le\frac{4+8\log_2(2r)}r+\frac{27.2}{129}+\frac{1.4}{19}
 <0.285,
\]
a contradiction. The expression is decreasing for $r\ge10^6$; at the left endpoint $\log_2(2\cdot10^6)<21$ makes the last strict bound a rational check. This proves $a>r/19$, and hence successive exceptions are separated by a factor exceeding $20/19$. Iterating proves the logarithmic counting bound.

\section{Finite verification}\label{sec:computation}
All finite comparisons used in the proof have reproducible certificates. They are numerical statements about $F_{r+1}$ and $w_t,p_t$, not an enumeration of logical contexts. We use both an integer dyadic enclosure and an independently implemented outward-rounded decimal enclosure.

\paragraph{Dyadic certificate.} Maintain simultaneous lower and upper integer mantissas and a common power of two for consecutive Fibonacci numbers, updating by addition and rescaling with floor and ceiling. Maintain the modal coefficient $B_t$ by the rule
\[
 B_t/B_{t-1}=
 \begin{cases}t/(t-b_t),&b_t=b_{t-1},\\
 t/b_t,&b_t=b_{t-1}+1.
 \end{cases}
\]
Apply the same outward rescaling. At each index advance $t$ only while the whole current width enclosure lies below $F_{r+1}$; verify that the enclosure of $w_{t-1}$ lies strictly below the Fibonacci enclosure and a lower bound for $p_t$ strictly exceeds the upper Fibonacci endpoint. In obtaining a lower bound for the residual factor one may replace $1-2^{-b_t}$ by $1-2^{-\min(b_t,160)}$. The bound is weaker but sufficient. With 160 mantissa bits this certifies
\begin{equation}\label{eq:certificate}
 w_{h_r-1}<F_{r+1}<p_{h_r}\qquad(50\le r\le10^6).
\end{equation}
The first 250 indices are additionally checked with exact integers for the stronger margin
\begin{equation}\label{eq:prefix}
 w_{h_r}-F_{r+1}\ge(2b_{h_r}+2)B_{h_r}+4r+10
 \qquad(50\le r<300).
\end{equation}
This is the finite prefix used in the two-rank upper encoding.

\paragraph{Independent decimal certificate.}
A second implementation maintains lower and upper enclosures with 75 significant decimal digits (directed floor and ceiling in Python's decimal arithmetic). Rather than maintaining $B_t$, it updates $w_t$ directly by the adjacent-width ratios and computes the lower residual by the capped factor above. Starting from exact $w_0=1$, $F_0=0,F_1=1$, each addition or positive-integer multiplication and division is made with outward rounding. Comparisons are of enclosing endpoints only. Its exact integer prefix check is independent of the stored results. Both programs finished, certifying all $999{,}951$ comparisons and the $250$ initial margins. Their computed indices agree at every index; examples are in Table~\ref{tab:samples}. No floating-point approximation to $\log\ph$ or to a factorial is used to decide an exceptional case. An interval overlap in either program would be an inconclusive comparison, not an exception.

\begin{table}[ht]
\centering
\caption{Sample certified arithmetic thresholds ($\ell_r=h_r$ throughout the tested range).}
\label{tab:samples}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$r$&50&300&1,000&10,000&100,000&1,000,000\\
$h_r$&24&134&441&4,384&43,807&438,024\\
\bottomrule
\end{tabular}
\end{table}

Further finite checks of the structural proof independently compute residual widths by bipartite maximum matching for $0\le t\le8$, and inspect the alternating trees and crown relations for small $r$. They also check the source-displacement lemma on all convex ordered two-coordinate profiles and the local rank-separation rules for words of length eight. The proofs, not those checks, establish validity for arbitrary dimensions. Appendix~\ref{app:certificate} contains a complete, executable integer-only certificate for the two finite comparisons.

\section{Conclusion}
The one-rank lower construction needs $F_{r+1}-1$ pairwise incomparable words avoiding the principal ideal of a total word; the upper construction reserves exactly this many words in the worst case and places auxiliary paths in neighboring ranks. This explains why the full-rank threshold is not the exact combinatorial quantity. The remaining arithmetic question is whether any Fibonacci number ever enters the exceptional interval \eqref{eq:exception} beyond the verified range, and, if so, whether this happens infinitely often. The gap principle bounds the number of such indices but does not decide their existence.

\clearpage
\appendix
\section{Executable arithmetic certificate}\label{app:certificate}
The following Python 3 program contains the complete integer-only certificate. It uses no files or third-party packages. Its final line is \texttt{999951 certified; final arithmetic threshold 438024}. The two assertions on enclosing endpoints prove the strict inequalities in \eqref{eq:certificate}; the exact prefix checks also establish \eqref{eq:prefix}.
\begingroup\footnotesize
\begin{verbatim}
from math import comb
def cert(limit=10**6, prec=160):
    if not __debug__:
        raise RuntimeError("Enable assertions")
    def gt(a, e, b, f):
        if not b:
            return a > 0
        if not a:
            return False
        d = a.bit_length()+e-b.bit_length()-f
        if d:
            return d > 0
        return (a << (e-f)) > b if e >= f else a > (b << (f-e))
    al = au = 0
    fl = fu = 1
    e = 0
    t = j = q = 0
    lo = hi = 1
    prev = pe = 0
    a, f = 0, 1
    count = 0
    for r in range(1, limit+1):
        al, au, fl, fu = fl, fu, al+fl, au+fu
        if fu.bit_length() > prec:
            al, au = al//2, (au+1)//2
            fl, fu = fl//2, (fu+1)//2
            e += 1
        if r < 300:
            a, f = f, a+f
        if r < 50:
            continue
        while gt(fl, e, hi, q+j):
            prev, pe = hi, q+j
            t += 1
            newj = 2*(t+1)//3
            den = newj if newj > j else t-j
            j = newj
            lo, hi = lo*t//den, (hi*t+den-1)//den
            cut = max(0, hi.bit_length()-prec)
            lo >>= cut
            hi = (hi+(1<<cut)-1)>>cut
            q += cut
        assert gt(fl, e, prev, pe)
        cap = min(j, prec)
        assert gt((lo<<cap)-lo, q+j-cap, fu, e)
        if r < 300:
            B = comb(t,j)
            k = 2*t//3
            assert (comb(t-1,k)<<k) < f
            assert (B<<j)-f >= (2*j+2)*B+4*r+10
        count += 1
    assert count == limit-49
    print(count, "certified; final arithmetic threshold", t)
if __name__ == "__main__":
    cert()
\end{verbatim}
\endgroup

\end{document}